\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Undecidability of integral positive semidefinite rank one and of one-cell attachment on a fixed six-manifold}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[One-cell attachments and integral rank one]{Undecidability of integral positive semidefinite rank one and of one-cell attachment on a fixed six-manifold}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}
\subjclass[2020]{Primary 55Q05, 03D35; Secondary 57R65, 11D72}
\keywords{cell attachment, Whitehead product, six-manifold, Diophantine set, minimum rank}

\begin{document}
\begin{abstract}
There is a fixed closed simply connected stably parallelizable smooth six-manifold with free integral homology and a fixed affine plane of primitive third homotopy classes on which the minimum number of lower-dimensional cells needed to kill a class is either one or two. Its one-cell locus is a universal computably enumerable relation. The same pair of primitive three-cell attachments kills the entire plane. Every member is killed by one ordinary three-cell rationally and at every prime localization, as well as modulo every integer with compatible congruence witnesses. The distinction between one and two is undecidable integrally. Undecidability already holds on a fixed affine line. A fixed integral linear map has the same undecidable minimum rank, one or two, even for positive semidefinite integral matrices. Rank one is possible over every strictly larger subring of $\Q$ containing $\Z$, and with compatible witnesses over all finite quotients. 

The construction uses Whitehead's quadratic functor and an integral tripartite cubic cup form. In dimension six all minima in the represented summand are ranks of lifts of bilinear targets, integrally, rationally, over the prime localization rings and modulo every integer. They equal the least number of framed two-sphere surgeries killing the incoming class in the trace. An explicit second family realizes each finite Set Cover minimum and has unbounded integral costs for primitive classes of local cost one everywhere. Dimension six is sharp among all closed simply connected smooth manifolds.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.14\textwidth}@{}}
\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
One fixed manifold & Universal one-cell locus and a fixed two-cell bound & \ref{thm:universal}, \ref{cor:surgery}\\
Integral linear constraints & Undecidable rank one even with positive semidefiniteness & \ref{thm:psd}\\
Any bilinear map & All attachment costs agree with minimum ranks & \ref{thm:allranks}\\
Variable manifolds & Every Set Cover optimum occurs & \ref{thm:setcover}\\
Dimension at most five & The one-cell problem is decidable & \ref{thm:sharp}\\
\bottomrule
\end{tabularx}
\end{center}
\Needspace{14\baselineskip}
\subsection*{One surgery or two}
Fix a computable enumeration $(S_e)$ of the computably enumerable subsets of the natural numbers. On one six-manifold there are fixed $a,b,c\in\pi_3$ for which the following table gives the number of framed surgeries required to kill $a+eb+nc$ in the trace. The classes being surgered are represented by embedded two-spheres.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}\toprule
Coefficients in the trace & $n\in S_e$ & $n\notin S_e$\\\midrule
$\mathbb Z$ & $1$ & $2$\\
$\mathbb Q$ or any $\mathbb Z_{(p)}$ & $1$ & $1$\\
$\mathbb Z/m$ for any $m\ge2$ & $1$ & $1$\\\bottomrule
\end{tabular}
\end{center}
A single fixed pair of spheres works in both integral columns. The distinction between them comes from the least rank of a matrix in a fibre of an integral bilinear map. Theorem~\ref{thm:allranks} identifies that minimum even when each new attachment can depend on the preceding ones. Theorem~\ref{thm:sharp} locates the dimension threshold for undecidability.

\section{A bilinear equation in the third homotopy group}
For finite free abelian $U,V,W$ and an integral bilinear map $\mu:U\otimes V\to W$ put $H=\operatorname{im}\mu$. The elementary decision to be represented is whether a specified element of $H$ is one product.
\begin{theorem}\label{thm:six}
There is a closed simply connected stably parallelizable smooth six-manifold $M_\mu$ with torsion-free homology, $b_3=0$, and a split inclusion $H\subseteq\pi_3(M_\mu)$. For $0\ne f\in H$ one ordinary cell of dimension two or three kills $f$ if and only if $f=\mu(u,v)$ for integral $u,v$. When this occurs it suffices to attach a three-cell along the vector $u$ in the $U$-summand of $\pi_2$. Analogous criteria hold over $\Q$ and $\Z_{(p)}$ when vanishing is tested after tensoring, with ordinary integral attachments. Any expression with $s$ products gives $s$ simultaneous three-cells killing the class.
\end{theorem}
\begin{proof}
Let $A_0=U\oplus V$. Start with a wedge of two-spheres on $A_0$ and attach four-cells along an integral basis for $\ker\mu$ in the mixed Whitehead summand. The resulting four-complex $X$ has
\[
 \pi_3X=\Gamma(U)\oplus H\oplus\Gamma(V).
\]
Indeed $\pi_3$ of the wedge is Whitehead's universal homogeneous quadratic group $\Gamma(A_0)$, with the mixed summand $U\otimes V$ corresponding to Whitehead brackets \cite{Whitehead}. Four-cells impose precisely the indicated relations by relative Hurewicz.

Consider a three-cell along $0\ne r=(u,v)$. Reorder its attachment before the four-cells. The intermediate three-complex has $H_3=H_4=0$, so Whitehead's sequence gives its third homotopy group $\Gamma(A_0/\Z r)$. The elements killed on $\pi_3X$ are consequently the images of
\[
 k\gamma(r)+[r,z],\qquad k\in\Z,\quad z=(a,b)\in A_0.
\]
This kernel formula also holds for nonprimitive $r$: quotienting by these elements makes the universal quadratic map constant on the cosets of $\Z r$, by $\gamma(x+nr)=\gamma(x)+n[x,r]+n^2\gamma(r)$. A null attachment or an attachment of dimension two adds a wedge summand and gives an injection on old classes.

If an element in the displayed kernel is a nonzero pure $f\in H$, then $k\gamma(u)+[u,a]$ and $k\gamma(v)+[v,b]$ vanish. Over $\Q$ the assignment $\gamma(u)\mapsto u^2$ identifies the quadratic group with the symmetric square and polarization with $[u,a]\mapsto 2ua$. If both components of $r$ were nonzero, the two polynomial identities would force $a=-ku/2$ and $b=-kv/2$. The mixed component $k\mu(u,v)+\mu(u,b)+\mu(a,v)$ would then vanish. Thus one component of $r$ is zero, leaving the single integral product $\mu(u,b)$ or $\mu(a,v)$. Conversely, a mixed product dies when its first factor is killed. Localization of abelian groups is exact and the same argument for the localized kernel holds; denominators in an attaching vector can be cleared by a unit of the coefficient ring.

To realize this test on a six-manifold, write $K=\ker\mu$, choose a basis $k_c=\sum k_{ijc}u_i\otimes v_j$, and introduce a free group $Z$ on the indices $c$. On the degree-two cohomology lattice $(U\oplus V\oplus Z)^*$ prescribe a symmetric trilinear form with $\lambda(u_i^*,v_j^*,z_c^*)=k_{ijc}$ and zero elsewhere apart from permutations. For every $x,y$, $\lambda(x,x,x)$ is divisible by six and $\lambda(x,x,y)$ is even, by the three distinct colours. Wall's integral spin realization with Pontryagin linear form zero and $b_3=0$ therefore applies \cite{Wall}. Its homology is free. The stable spin bundle over a six-complex is classified by $p_1/2$, so this manifold is stably parallelizable since $H^4$ is torsion free.

We spell out how the topological relations on $\pi_3$ follow. Let $A=U\oplus V\oplus Z$. Realize $H_2(M)=A$ by a wedge $L$ of two-spheres. The pair of its mapping cylinder is $3$-connected by the homology sequence and relative Hurewicz, as $H_3(M)=0$. Represent a basis of $H_4(M)=H_4(M,L)=\pi_4(M,L)$ by disks, giving a four-complex $D$ mapping to $M$. The boundary homomorphism to $\Gamma(A)$ has as coefficients the evaluations of cup squares and mixed products on those cycles; this is the Hopf-invariant description of the Whitehead sequence. Poincar\'e duality identifies the generators of $H_4(M)$ with degree-two classes and these evaluations with contractions of $\lambda$. In particular contractions with $Z^*$ give exactly $K$ in $U\otimes V$, whereas contractions with $U^*,V^*$ lie in $V\otimes Z,U\otimes Z$ respectively. Hence $H$ is a direct summand of $\pi_3D=\pi_3M$. The map $D\to M$ induces homology isomorphisms through degree four. By relative Hurewicz it is at least $4$-connected and admits a relative CW model with cells of dimensions at least five. The projection $A\to U\oplus V$ extends to $D\to X$ since it kills the two other sets of relations. After a three-cell attachment to $M$ make the attachment on $D$ representing the same second homotopy vector; the remaining relative cells have no effect on $\pi_3$. The extended map to $X$ with its projected attachment proves necessity. Upstairs the included element corresponding to each product is itself the bracket of the two sphere classes, which proves sufficiency as well as the assertion for several products.
\end{proof}

\begin{theorem}\label{thm:allranks}
For $k=\Z,\Q,\Z_{(p)}$ or $\Z/m$ ($m\ge2$), write $H_k=H\otimes k$ and regard $\mu_k:U_k\otimes V_k\twoheadrightarrow H_k$ as the scalar extension of the surjection onto its integral image. For every $f\in H_k\subset\pi_3(M_\mu)\otimes k$, its minimum number of arbitrary successive two- or three-cells is precisely
\[
  \rho_k(f)=\min\{s:f=\textstyle\sum_{j=1}^s\mu_k(u_j,v_j)\}.
\]
Thus the optimal attachments may all be three-cells attached simultaneously to the original manifold.
\end{theorem}
\begin{proof}
A product expression yields simultaneous attachments to the first-factor vectors; lift them integrally modulo $m$, and clear denominators by units over $\Q$ or $\Z_{(p)}$. The bracket formula then gives the upper bound.

For the converse work first in $X$ of Theorem~\ref{thm:six}, and denote $U\oplus V$ by $A_0$ and $\ker\mu$ by $K$. A sequence may include two-cells, each homotopically a new two-sphere under the preceding simply connected space. If $t$ two-cells and $j$ three-cells have been attached, its second homotopy group is the quotient of $A_0\oplus\Z^t$ by $j$ attaching vectors, using Hurewicz and the integral cellular chains. Choose lifts of these vectors to the free lattice at each stage. Let $R\subset A_0$ be the saturation of all their projections to the initial summand. Then $R$ is a direct summand of rank at most $j$. Write $q:A_0\to A'=A_0/R$ and form $Y$ from a wedge of two-spheres on $A'$ by attaching four-cells along the elements $\Gamma(q)(K)$. The initial map $X\to Y$ induced by $q$ extends over the whole sequence: send the new two-sphere summands trivially and extend over three-cells since their second homotopy vectors map to zero. One may order the two- and three-cells as originally attached. For the six-manifold itself first carry each attachment forward from its four-skeleton model through the projection $D\to X$ of Theorem~\ref{thm:six}. The relative cells of dimension at least five do not affect $\pi_2$ or $\pi_3$ at any stage. Thus vanishing on the six-manifold also implies vanishing in this $Y$.

We have $\pi_3Y=\Gamma(A')/\Gamma(q)(K)$. Choose any matrix $B_0\in U_k\otimes V_k$ above $f$. Since $f$ dies, right exactness of scalar extension shows that for some $B\in B_0+K_k$ its image in $\Gamma(A')\otimes k$ is zero. The homogeneous quadratic map $a\mapsto a\otimes a$ gives a natural homomorphism $\Gamma(A_0)\to A_0\otimes A_0$. It sends the mixed matrix $B$ over $k$ to
\[
                P_B=\begin{pmatrix}0&B\\ B^{\mathsf T}&0\end{pmatrix}.
\]
This integral formula also applies in characteristic two. In an integral basis adapted to $R$, its submatrix on the quotient $A'$ is zero since $(q\otimes q)(P_B)=0$. Therefore $P_B$ is a sum of at most $2\operatorname{rank}R$ simple matrices: take the distinguished rows and then the distinguished columns in the remaining rows.

Over $\Z,\Z_{(p)},\Q$ or $\Z/p^a$, the minimum simple-matrix count is the number of nonzero Smith invariants. Over a principal local Artinian ring this follows because the image needs that many generators, and every submodule of a module generated by $h$ elements is generated by at most $h$ (lift to a submodule of a free module of rank $h$ and use Smith form). Permuting the two column blocks identifies $P_B$ with the direct sum of $B$ and its transpose. Thus its count is twice the count for $B$ over each of these rings. For $k=\Z/m$ take the maximum over its prime-power factors, using the Chinese remainder theorem to combine simple expressions after padding with zeros. Hence $B$ is a sum of at most $j$ simple matrices. Since $B$ still maps to $f$, this proves the lower bound.
\end{proof}

\section{One fixed manifold and every computably enumerable set}
Let $(S_e)_{e\ge0}$ be a standard universal enumeration of the computably enumerable subsets of $\mathbb N$, so that $\{(e,n):n\in S_e\}$ is computably enumerable complete. A vanishing condition over a ring refers to the image of the integral homotopy class in the third homotopy group tensored with that ring.
\begin{theorem}\label{thm:universal}
One manifold $M$ as in Theorem~\ref{thm:six} has three fixed classes $a,b,c$ such that $f_{e,n}=a+eb+nc$ is primitive and the minimum number of ordinary two- or three-cells needed to kill it is
\[
 \begin{cases}1& n\in S_e,\\2&n\notin S_e.\end{cases}
\]
In the positive cases the one three-cell may be required to attach along a primitive class. Two fixed three-cells along independent primitive classes kill the whole affine plane. For every parameter pair a single ordinary three-cell suffices over any subring $\Z\subsetneq R\subseteq\Q$, in particular over every $\Z_{(p)}$, and modulo every integer $m\ge2$. The mod-$m$ attaching vectors can be chosen compatibly in reduction. These one-cell witnesses may depend on the localization. All statements concern the same $M$ and the same representatives of the parameter plane.
\end{theorem}
\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem there is one fixed integral polynomial $P(e,n,z)$ with integer witnesses $z$ for the universal relation, using sums of four squares to impose nonnegativity if needed \cite{DPRM}. Replace $P=0$ by
\[
                  \big((2+u_1^2+u_2^2+u_3^2+u_4^2)t-1\big)P(e,n,z)=0 .
\]
Its integral solution set in the parameters is unchanged. It has witnesses at all parameters over $\Q$ and over every $\Z_{(p)}$: take $u=0,t=1/2$ for $p\ne2$ and $u=(1,0,0,0),t=1/3$ for $p=2$. More generally any subring $R$ strictly between $\Z$ and $\Q$, or $\Q$ itself, contains $1/p$ for some prime $p$ by B\'ezout. Write $p-2$ as a sum of four squares and take $t=1/p$. The prime-local choices also define a single tuple in $\widehat{\Z}$ by its local components. Introduce intermediate variables for a fixed arithmetic circuit and replace its gates by a fixed finite list $q_j(x)=0$ of affine quadratic equations, retaining $e,n$ as two affine variables. This preserves the witnesses and the compatibility, since each gate has a determined output.

Homogenize each $q_j$ to degree two and choose an integral bilinear expression $B_j(x,y)$ with $B_j(x,x)$ equal to that homogenization. Assign each monomial to an ordered pair of coordinates; coefficients need no division by two. Coordinates start at $0$, the homogenizing coordinate. Define a fixed integral bilinear map with components
\[
 x_0y_0,\qquad x_i y_0-x_0y_i\ (i>0),\qquad B_j(x,y)\ (\text{all }j),\qquad
 x_e y_0,\ x_n y_0.
\]
Let $w_{e,n}$ have first coordinate $1$, all constraints zero, and last coordinates $e,n$. Over any commutative ring, a product with this value has $x_0,y_0$ units and $x_i/x_0=y_i/y_0$ for every $i$. This gives precisely a normalized solution to the affine system; conversely one may take $x_0=y_0=1$ and $x=y$ equal to its homogenized witness. Call the output lattice $W_0$ and its first coordinate $\ell$.

We enforce the upper bound two without adding unwanted single products. Enlarge the target by one scalar and use three diagonal blocks of a new bilinear map. The first is the map above with added scalar zero. In the second use $\Z\otimes W_0\to W_0\oplus\Z$, $(s,w)\mapsto(sw,s\ell(w))$; in the third use $\Z\otimes\Z$, $(s,t)\mapsto(0,st)$. For each ordered pair of distinct blocks add the entire tensor product of its row and column input groups as a new output block, with value the corresponding mixed outer product. Target the vector $(w_{e,n},0)$ with all mixed outputs zero. Over any integral domain a nonzero decomposable tensor with these off-diagonal blocks zero is supported in a single diagonal block: nonzero row and column components cannot occur with distinct indices. Neither of the two added diagonal blocks alone hits the target since $\ell(w_{e,n})=1$. Together they express it as $(w_{e,n},1)+(0,-1)$. Thus the target lies in the integral image lattice and is primitive there by its first coordinate. The second and third blocks use fixed, independent primitive row vectors for this two-product expression. The parameter classes and their differences belong to the integral image, and the three coordinates give the claimed affine plane.

Apply Theorem~\ref{thm:six}. A normalized integral witness for the first block gives a primitive row vector. The local witnesses similarly give a bracket after inverting denominators, which are units at the indicated primes. For $m$ finite reduce the profinite witness, lift the two vectors to arbitrary integral representatives, taking the row's homogenizing coordinate to be exactly one. The bilinear difference from the target is in $mH$: this follows by checking in the full image lattice at each prime, as follows. For each prime $p$ the rational local equality lies in $H\otimes\Z_{(p)}$ and its chosen local vectors lie in the corresponding input lattices localized at $p$. Thus for each $p^j\Vert m$ the difference of the lifted product and target belongs to $p^j H_{(p)}$, by bilinearity with the chosen local equality in the lattice $H_{(p)}$. Intersecting inside $H$ yields $mH$. Killing the lifted row makes the class divisible by $m$. Its reductions are compatible, and the resulting attachment is an ordinary three-cell. No finiteness or effectiveness assertion about the size of the integral witnesses is needed.
\end{proof}
In particular no algorithm approximates this integer minimum within any multiplicative factor strictly smaller than two in the usual minimization sense of returning a feasible cost. Every class in the plane passes the one-cell tests at every arithmetic localization. The global compatibility of a single integral attaching vector is the undecidable issue.

\begin{theorem}[Minimum rank in fixed integral fibres]\label{thm:psd}
There is a fixed surjective integral linear map $T$ from a rectangular matrix lattice onto a free lattice, and a primitive affine family $b_{e,n}$, such that
\[
 \min_{T(A)=b_{e,n},\ A\ \mathrm{integral}}\operatorname{rank} A
 =\begin{cases}1&n\in S_e,\\2&n\notin S_e.\end{cases}
\]
The same statement holds for a fixed linear map on symmetric matrices, both with and without the requirement $A\succeq0$. In the symmetric construction all positive cases admit $A=xx^{\mathsf T}$ with $x$ primitive. For every input there are rank-one witnesses over every subring $\Z\subsetneq R\subseteq\Q$ and compatible decomposable witnesses modulo all $m$. In either construction a single fixed affine line has a computably enumerable complete rank-one locus.
\end{theorem}
\begin{proof}
Linearize the three-block bilinear map above and take the integral image as target. Over $\Z$ the number of simple summands equals matrix rank by Smith form. The two fixed rows realize the upper bound.

For the symmetric assertion use a vector with blocks $x,(s,w),t$, where $x$ belongs to the homogenized quadratic system, $w\in W_0$ and $s,t$ are scalars. Let $B(x,x)$ denote the first bilinear map evaluated on the diagonal. On $zz^{\mathsf T}$, for $z=(x,(s,w),t)$, prescribe outputs
\[
 (B(x,x)+sw,\ s^2-t^2),\qquad
 x(s,w)^{\mathsf T},\quad xt,\quad (s,w)t .
\]
These are integral linear functions of upper triangular entries, with each mixed monomial read once. Target $(w_{e,n},0)$ followed by zeros. The sum of the squares of the two vectors
$(0,(1,w_{e,n}),0)$ and $(0,0,1)$ is a positive semidefinite rank-two solution, so again take the image lattice. Primitivity follows from the first output coordinate.

Any symmetric integral rank-one matrix is $czz^{\mathsf T}$ for a primitive integral $z$ and a nonzero integer $c$, by taking a primitive generator of the rational column line and using B\'ezout. The mixed outputs force a single nonzero block. The scalar constraint excludes the second block with $s\ne0$ and the third with $t\ne0$. The second block with $s=0$ has zero image. In the first block $cx_0^2=1$, forcing $c=1$ and $x_0=\pm1$. Normalization yields the original affine witness. Conversely the normalized witness gives a square, including over each indicated ring. The profinite choices give compatible squares modulo all $m$ by the image-lattice argument above. Finally fix $e$ indexing a computably enumerable complete set.
\end{proof}

In particular every fibre in the symmetric example contains a sum of two integral squares of vectors. Even under this promise there is no computable upper bound in the input length for the least size of a successful single vector. A finite box search would decide the rank-one locus. The constraints here are fixed linear measurements, which may involve sums of entries.

\begin{corollary}\label{cor:surgery}
The minimum in Theorem~\ref{thm:allranks} is also the minimum number of framed surgeries on two-spheres needed for the image of the incoming class in the smooth surgery trace to vanish with the given coefficients. In particular the undecidable one-versus-two distinction on the fixed manifold of Theorem~\ref{thm:universal} holds for traces of ordinary smooth surgeries. The same two disjoint framed spheres suffice for its entire parameter plane.
\end{corollary}
\begin{proof}
Represent the finitely many required elements of $\pi_2(M)$ simultaneously by pairwise disjoint smoothly embedded two-spheres by general position in dimension six. Each has oriented normal bundle of rank four with vanishing second Stiefel--Whitney class, since $M$ and the two-sphere are spin. Such bundles over $S^2$ are classified by $\pi_1(\mathrm{SO}(4))=\Z/2$ and therefore admit framings. Attaching index-three handles to the outgoing boundary of $M\times[0,1]$ gives a seven-dimensional smooth trace homotopy equivalent under the incoming boundary to these three-cell attachments. Conversely each such surgery contributes one three-cell to the trace. The lower bound also applies when the surgeries are performed successively on changed outgoing boundaries.
\end{proof}

\begin{corollary}\label{cor:five}
There is a closed simply connected stably parallelizable smooth six-manifold with free integral homology, $b_2=5$ and $b_3=0$, having infinitely many primitive third homotopy classes each of integral cost two and rational, prime-local and mod-$m$ cost one for every $m\ge2$. Two fixed primitive three-cell attachments kill them all. Compatible witnesses exist over every finite quotient.
\end{corollary}
\begin{proof}
Take $U=V=\Z^2$, $W=\Z^3$, and
\[
 \mu(x,y)=\big(x_0y_0,\ x_1y_0-x_0y_1,\ (2x_1-x_0)(3y_1-y_0)\big).
\]
The integral image is all of $W$: the two mixed coordinate images add to $(0,0,-5)$, while the $(1,1)$ coordinate contributes $(0,0,6)$; the first two output coordinates are also spanned modulo the third. Its kernel therefore has rank one, giving $b_2=2+2+1=5$ in Theorem~\ref{thm:six}. For $j\ge0$ use the primitive targets $(1,0,6j^2+j)$. A single integral product forces $x_0y_0=1$ and the normalized coordinates $t=x_1/x_0=y_1/y_0$ to obey $(2t-1)(3t-1)=6j^2+j$. The two roots are $j+1/2$ and $1/3-j$, both nonintegral. At each prime one of their denominators is a unit. Choosing these roots componentwise in $\widehat{\Z}$ gives compatible witnesses modulo every $m$. Their first normalized coordinates equal one, so all local and modular attaching vectors can be taken primitive on lifting. Every integral lift of the target to a $2$ by $2$ matrix is the sum of its two rows. This gives the fixed upper bound two by attaching along the two row basis vectors. The first coordinate one guarantees cost at least one for every listed coefficient ring.
\end{proof}

\section{Set cover as the minimum number of cells}
Let $E$ be a finite set, covered by $S_1,\ldots,S_r$ with $r\ge1$. For $T\subseteq E$, let $\tau(T)$ denote the smallest number of these sets whose union contains $T$, with $\tau(\varnothing)=0$. Choose distinct primes $p_e$ for the elements of $E$ and put $a_i=\prod_{e\notin S_i}p_e$.
\begin{theorem}\label{thm:setcover}
There is a closed simply connected stably parallelizable smooth six-manifold with free integral homology, $b_2=3r-1$, $b_3=0$, and a primitive $f\in\pi_3$, for which the least number of successive two- or three-cells killing $bf$, $0\ne b\in\Z$, is
\[
                 \max\{1,\tau(T_b)\},\qquad
                 T_b=\{e\in E:p_e\nmid b\}.
\]
Every $T\subseteq E$ occurs as $T_b$. For vanishing over $\Z[\mathcal P^{-1}]$, where $\mathcal P$ is any set of primes, the same formula holds with $T_b=\{e:p_e\notin\mathcal P,\ p_e\nmid b\}$. In particular, rationally and at each prime localization the cost is one. The integral minimum is also the minimum number of framed two-sphere surgeries killing the class in the trace.
\end{theorem}
\begin{proof}
Take $U=V=\Z^r$ and let $\mu(U\otimes V)\subseteq\Z^{r(r-1)+1}$ record every off-diagonal matrix entry and the weighted trace $\sum_i a_i B_{ii}$. We have $\gcd_i a_i=1$ because the $S_i$ cover $E$. Thus the image is the full target, the kernel is free of rank $r-1$, and the last target basis vector $f$ is primitive. The tripartite cubic of Theorem~\ref{thm:six} gives the stated Betti numbers and the primitive lift of $f$.

Every lift of $bf$ is a diagonal matrix $\mathrm{diag}(d_i)$ satisfying $\sum_i a_i d_i=b$. Its least simple-matrix count over $\Z$ is its number of nonzero diagonal entries. Such a lift with support contained in a nonempty $J\subseteq[r]$ exists precisely when $\gcd_{i\in J}a_i$ divides $b$. This gcd is the product of $p_e$ over all $e$ missed by the sets indexed by $J$. Thus every feasible support covers $T_b$ and every nonempty covering family of $T_b$ contains a feasible support. Nonzero $b$ requires a nonempty support even when $T_b=\varnothing$. Apply Theorem~\ref{thm:allranks}. Choosing $b=\prod_{e\notin T}p_e$ gives $T_b=T$. The proof of that theorem over a localized principal ideal domain only uses exactness of localization, Smith form and clearing denominators by units, so it applies unchanged to $\Z[\mathcal P^{-1}]$. The localized gcd retains only the non-inverted primes, proving the asserted formula. Corollary~\ref{cor:surgery} proves the corresponding surgery minimum. An optimal support uses the fixed primitive row basis vector for each of its diagonal entries, so its attachments can be made on pairwise disjoint two-spheres of the original manifold.
\end{proof}
In particular on the family specified by the integral coefficient lists $(a_1,\ldots,a_r)$ with gcd one, deciding whether the cost of $f$ is at most $s$ is NP-complete. A certificate is a subset of at most $s$ coefficients with gcd one. For the reduction from Set Cover \cite{Karp}, use the first $|E|$ primes and $b=1$; their binary lengths, the products $a_i$ and the time needed to compute them by sieving are polynomial in the incidence input size. This complexity statement uses the displayed algebraic presentation of the manifold family.

\begin{corollary}\label{cor:gap}
For every $r\ge1$ there is such a six-manifold with $b_2=3r-1$, $b_3=0$ and a primitive third homotopy class whose integral cell and surgery costs are exactly $r$. Its rational and all prime-local cell costs are one, and its cost modulo every $m\ge2$ is one, with compatible witnesses over all moduli. The same $r$ primitive three-cell attachments kill every integral multiple of the class.
\end{corollary}
\begin{proof}
Use $E=[r]$, $S_i=\{i\}$, and $b=1$. The entire set then requires $r$ columns in the covering family. For each rational prime $p$, choose $i(p)$ with $a_{i(p)}$ a $p$-adic unit. In the $p$-component use the single row vector $e_{i(p)}$ and column vector $a_{i(p)}^{-1}e_{i(p)}$. These pairs define one pair in the profinite completions. Their reductions modulo $m$ give a single product over $\Z/m$, compatibly for all $m$ by the Chinese remainder theorem. Any lift of the row to an integral vector gives an ordinary three-cell witness modulo $m$. The image of $f$ is nonzero since it spans a direct summand. The $r$ row basis spheres give the last assertion.

There is a matching general upper bound on the integral cost in Theorem~\ref{thm:allranks}. Suppose $hf$ is one integral product for $0\ne h\in\Z$ and $f$ is one product over every prime localization. For each $p\mid h$ clear the local denominators to write $h_pf$ as one integral product with $p\nmid h_p$. The integers $h$ and all these $h_p$ have gcd one. B\'ezout gives an expression of $f$ as at most $1+\omega(|h|)$ integral products, where $\omega$ counts distinct prime divisors. In the singleton example $a_i f$ is one integral product, and $\omega(a_i)=r-1$, so equality holds.
\end{proof}

\section{Ranks of lifts of a bilinear value in homotopy degree four}
For a coefficient ring $k$ and $w\in W$ put $\rho_k(w)=\min\{s:w=\sum_{i=1}^s\mu_k(u_i,v_i)\}$, with infinity if no expression exists. This is the smallest number of simple tensors in a lift of $w$ through the linear map $U_k\otimes V_k\to W_k$.
\begin{theorem}\label{thm:four}
There is a finite simply connected five-complex $Y$ and a closed simply connected stably parallelizable smooth ten-manifold $N$ with split copies of $W$ in their fourth homotopy groups. In either space $\rho_k(w)$ is exactly the least number of arbitrary successive cells of dimensions two through four killing $w$ in $\pi_4\otimes k$. Vanishing of the loop Hurewicz image gives the same cost. This holds for $k=\Z,\Q,\Z_{(p)},\Z/m$.
\end{theorem}
\begin{proof}
Use a wedge of two-, three- and four-spheres indexed respectively by bases $x_i,y_j,z_h$ of $U,V,W$. Attach five-cells along $[x_i,y_j]-\sum_h\mu_{ijh}z_h$. A sum of products is killed by attaching one three-cell along each row vector. Clear denominators by units over localizations; lift a modular expression integrally to obtain a difference divisible by $m$ in the original $W$. This proves the upper bound, including for the loop Hurewicz test.

For the lower bound take the cellular Adams--Hilton algebra of the wedge, free associative on the desuspended letters $x,y,z$ of weights $1,2,3$. The five-cells add degree-four generators whose differentials are $xy-yx-\sum\mu_{ijh}z_h$, up to the common choice of signs. The wedge has zero differential, so we may use exactly these representative cycles. Use the linear map on words of degree three taking $xy$ to $\mu(x,y)$, $z_h$ to its corresponding vector, and $yx,xxx$ to zero. Each old relator maps to zero. On attaching arbitrary sequential cells take the relative free model and project the underlying algebra back to the wedge, by killing all adjoined generators. The projected boundaries lie in the two-sided ideals of the projected differentials, by Leibniz. In degree three original degree-three relators have only scalar multipliers. A two-cell has zero projected differential. A new three-cell gives a vector $u$ of weight one, and the indicated map on degree three sends its ideal into $\mu_k(u,V_k)$. A four-cell gives a weight-two expression consisting of a single vector $v$ on $y$ and a quadratic polynomial on $x$. Its ideal maps into $\mu_k(U_k,v)$. Thus each cell contributes at most one product to any $w$ whose loop Hurewicz class vanishes. This applies integrally and after the indicated coefficient changes, by the cellular Adams--Hilton comparison on free chains \cite{AH}. Before the new cells the same linear map on degree-three cycles vanishes on all boundaries, yielding a left inverse on $W$ after loop Hurewicz.

Embed the five-dimensional finite CW model up to homotopy as a smooth Euclidean regular neighbourhood in $\mathbb R^{11}$ and take its boundary $N$. Its spine projection is $5$-connected by dual handles, inducing an isomorphism on $\pi_4$. In particular all old sphere classes and their stated bracket relations lift. A sequence of cell attachments on $N$ maps to the corresponding sequence on $Y$ by pushing each attachment forward in turn. Naturality gives the same lower bound, and the lifted brackets give the upper bound on $N$.
\end{proof}
On the family of bilinear maps in the proof, a rational one-cell test is equivalent to solving arbitrary affine systems over $\Q$, by the bilinear homogenization before inserting the local factor. The reverse reduction uses the rational bilinear equations themselves. This is a family statement; the fixed-manifold undecidability above is integral. Related undecidability results for the extension of continuous maps were obtained by \v{C}adek and collaborators \cite{Cadek}.

\section{Sharpness of dimension six}
\begin{theorem}\label{thm:sharp}
On every fixed closed simply connected smooth manifold of dimension at most five, the integral one-cell test on $\pi_3$ with attaching dimensions two or three is decidable. Dimension six is therefore minimal for Theorem~\ref{thm:universal}, even when the comparison manifolds have arbitrary stable tangent bundle and arbitrary integral homology.
\end{theorem}
\begin{proof}
A two-cell at a simply connected space splits off. For a three-cell attachment $X\hookrightarrow Y$ the relative homology sequence gives $H_3(X)\hookrightarrow H_3(Y)$, so a class with nonzero Hurewicz image survives. We may accept the zero class immediately.

In dimension five Poincar\'e duality gives $H_4(X)=H^1(X)=0$, and the relative sequence gives $H_4(Y)=0$. Write $A=H_2(X)=\pi_2(X)$ and $r\in A$ for the attaching vector. Whitehead's exact sequence embeds $\Gamma(A)$ in $\pi_3(X)$ with image the Hurewicz kernel and embeds $\Gamma(A/\Z r)$ similarly in $\pi_3(Y)$. Thus for $\beta\in\Gamma(A)$ we must decide whether $\beta=k\gamma(r)+[r,z]$ for some $r,z\in A$ and $k\in\Z$, by the universal quotient calculation above.

Write $A=F\oplus T$ with $F$ a finite-rank free lattice and $T$ finite. In the decomposition $\Gamma(A)=\Gamma(F)\oplus(F\otimes T)\oplus\Gamma(T)$, put $r=(p,t)$, $z=(a,s)$. The case $p=0$ requires only finitely many choices of $t$; for each fixed $r$ the kernel is generated by $\gamma(r)$ and its brackets with a fixed finite generating set of $A$, so Smith normal form gives a finite test. For $p\ne0$, put $P$ equal to the rational quadratic polynomial of the free component of $\beta$ under $\gamma(x)\mapsto x^2$. Necessarily $P=k p^2+2pa$. If $P\ne0$, factorization gives finitely many primitive directions for its linear factor $p$. Writing $p=m p_0$ with $p_0$ primitive, the integer $m$ divides every coordinate of the nonzero free component of $\beta$, since $k\gamma(m p_0)+[m p_0,a]$ is a multiple of $m$ in $\Gamma(F)$. This leaves finitely many $r$ for the preceding Smith test.

If $P=0$, the symmetric algebra over $\Q$ is a domain, so $2a=-kp$. Thus $kp$ must be coordinatewise even, and the two remaining components of the required element are
\[
            p\otimes s+(kp/2)\otimes t,\qquad k\gamma(t)+[t,s].
\]
Write $h$ and $h'$ for the exponents of $T$ and $\Gamma(T)$, taking one for a trivial group. Both expressions and the parity condition are determined by $t,s\in T$, by $p$ modulo $2hF$, and by $k$ modulo $2hh'$. These are finite searches; any residue vector has a nonzero lift when $F$ has positive rank, and $a=-kp/2$ then witnesses the free condition. If $F=0$ the case $p=0$ already decides the test. This proves decidability without a homology restriction.

In dimension four, $A=H_2(X)$ is free and the homotopy type is a wedge of two-spheres with one four-cell, obtained by relative Hurewicz as above. Write $q_0\in\Gamma(A)$ for the attaching class; its matrix is the unimodular intersection form. A lift $\beta\in\Gamma(A)$ passes exactly if some $P_\beta+tP_{q_0}$, $t\in\Z$, is zero or has a rational linear factor. For necessity reorder the three-cell before the four-cell and use the kernel formula. For sufficiency take the primitive integral direction of that factor: $\Gamma(A/\Z r)$ is then free, so rational vanishing in it implies integral vanishing. At rank at least three, a nonzero order-three minor of the nonsingular leading matrix of $P_{q_0}$ gives a nonzero cubic polynomial in $t$. A quadratic with a linear factor has rank at most two, so test its finitely many integer roots. At rank two the discriminant after removal of its common factor four has the shape $D(t)=\pm t^2+Bt+C$, since the intersection form has determinant $\pm1$. A rational factor exists exactly when $D(t)=v^2$ for an integer $v$. Negative leading coefficient leaves finitely many $t$ with $D(t)\ge0$. A positive coefficient gives $(2t+B-2v)(2t+B+2v)=B^2-4C$, a divisor and parity test. If the right side is zero there is a solution exactly when $B$ is even. Ranks zero and one are immediate. Among simply connected closed manifolds of dimension two or three, $S^2$ has its whole third homotopy group killed by attaching along its fundamental two-sphere, and $S^3$ has only the Hurewicz class.
\end{proof}

There is no total computable bound on the size of a successful integral attaching vector as a function of the parameters in Theorem~\ref{thm:universal}. For a fixed vector on this explicit model the quadratic kernel and the old relation sublattice give a finite integer linear-membership test. Indeed the four-skeleton has precisely the contractions described above, and the same reordering argument applies with all of them retained. A computable bound would make the finite search decide the universal relation.
\subsection*{Open question}
What is the least second Betti number of a fixed closed simply connected smooth six-manifold for which the integral one-cell test is undecidable? Corollary~\ref{cor:five} realizes persistent local failure at five generators. Encoding an arbitrary computably enumerable set in the cubic cup form uses many more.


\begin{thebibliography}{9}\raggedright
\bibitem{Whitehead} J. H. C. Whitehead, On simply connected, four-dimensional polyhedra, Comment. Math. Helv. 22 (1949), 48--92.
\bibitem{Wall} C. T. C. Wall, Classification problems in differential topology V: on certain 6-manifolds, Invent. Math. 1 (1966), 355--374.
\bibitem{DPRM} Yu. V. Matiyasevich, \emph{Hilbert's Tenth Problem}, MIT Press, 1993; J. P. Jones, Universal Diophantine equation, J. Symbolic Logic 47 (1982), 549--571.
\bibitem{AH} J. F. Adams and P. J. Hilton, On the chain algebra of a loop space, Comment. Math. Helv. 30 (1956), 305--330.
\bibitem{Cadek} M. \v{C}adek, M. Kr\v{c}\'al, J. Matou\v{s}ek, L. Vok\v{r}\'inek and U. Wagner, \href{https://arxiv.org/abs/1302.2370}{Extendability of continuous maps is undecidable}, Discrete Comput. Geom. 51 (2014), 24--66.
\bibitem{Smale} S. Smale, On the structure of 5-manifolds, Ann. of Math. 75 (1962), 38--46.
\bibitem{Karp} R. M. Karp, Reducibility among combinatorial problems, in \emph{Complexity of Computer Computations}, Plenum, 1972, 85--103.
\end{thebibliography}
\end{document}